\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=.96in,vmargin=.87in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,unicode]{hyperref}

\newcommand{\pithere}{\pi_{\therefore}}
\newcommand{\pidot}{\pi_{\cdot\text{-}}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathcal R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\pstar}{\rho_k}
\hypersetup{pdftitle={Uniform Turan densities of stars},pdfauthor={Matthew Teschke}}
\title{Uniform Tur\'an densities of stars}
\author{Matthew Teschke}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We determine the two uniform Tur\'an densities of the $3$-uniform star with
$k$ leaves for all $k\ge3$, including the cases $4\le k\le8$ of Schacht's
questions. For all $k\ge5$ we give a common analytic proof. We sample
two transitive cliques in a palette digraph and match their vertices
along missing cross edges. A bound by two squares separates the two
endpoints of each matched pair. For $k=4$ we use a weighted bound on
transitive-triangle-free digraphs and an explicit finite integer check.
We also describe the equality cases for weighted palettes.
\end{abstract}

\section{Density notions and the palette reduction}\label{sec:palette}

Let $S_k$ be the $3$-uniform hypergraph on a center and $k$ leaves whose edges
consist of the center together with any two distinct leaves.
Thus a $3$-graph is $S_k$-free precisely when every vertex link is
$K_k$-free. Schacht asked for the extremal density under each of two
uniformity conditions, in both cases for $k\ge4$
\cite[Problem~3.4, p.~4650, and Problem~4.3(ii), p.~4653]{Schacht}.
The second condition allows the test set of ordered pairs to be arbitrary.

\begin{definition}[Uniform densities]
For a $3$-graph $H$ on $n$ vertices let $I(x,y,z)$ be the indicator that
$\{x,y,z\}$ is an edge, zero if any indices coincide. The $\therefore$ condition
at parameters $(d,\mu)$ is
\[
 \sum_{x\in X,y\in Y,z\in Z} I(x,y,z)
 \ge d|X||Y||Z|-\mu n^3
\]
for all subsets $X,Y,Z$ of the vertex set $V$. The $\cdot\text{-}$ condition is
\[
 \sum_{x\in X,(y,z)\in W} I(x,y,z)
 \ge d|X||W|-\mu n^3
 \qquad(X\subseteq V,\ W\subseteq V^2).
\]
For either symbol, $\pi(F)$ with that subscript is the supremum of the
$d\in[0,1]$ for which, for every $\mu>0$, arbitrarily large $F$-free
$3$-graphs satisfy the corresponding condition. Here copies need not be induced.
\end{definition}

Taking $W=Y\times Z$ gives $\pidot(F)\le\pithere(F)$.
Reiher, R\"odl and Schacht~\cite{RRS} gave the construction underlying the
lower bound for stars. Lamaison and Wu~\cite{LW} proved its optimality
for $\pithere(S_k)$ when $k\ge48$. Lin and Zhou~\cite{LZ} extended this
range to $k\ge9$.
The five intervening values are the subject of
\cite[Conjecture~5.1]{LZ}. The case $k=3$ is the broken tetrahedron
\cite{GKV,Lam}. We treat the full range below.

\begin{theorem}\label{main}\normalfont
For every integer $k\ge3$, putting $r=k-1$ and $q=1/r$, we have
\[
 \pithere(S_k)=\pidot(S_k)=\pstar:=1-3q+3q^2
 =\frac{k^2-5k+7}{(k-1)^2}.
\]
\end{theorem}

\begin{definition}[Palette]
A palette $P=(C,A)$ has a finite nonempty color set $C$ and a set
$A\subseteq C^3$ of ordered triples, with repetitions permitted. Its density
is $d(P)=|A|/|C|^3$. It is $F$-good if there are a linear order of $V(F)$
and a map $\phi:\binom{V(F)}2\to C$ such that every edge $i<j<l$ has
$(\phi(ij),\phi(il),\phi(jl))\in A$. Otherwise it is $F$-bad.
\end{definition}

We use Lamaison's palette theorem~\cite[Theorem~1.1, p.~4]{Lam}
in the form given by Lin and Zhou~\cite[Theorem~2.2, p.~3]{LZ}.
For every $3$-graph $F$,
\[
 \pithere(F)=\sup_{P\ \text{is }F\text{-bad}} d(P).
\]
In fact only the upper bound is needed from this theorem. Lamaison uses
one subset $S$. Taking $X=Y=Z=S$ and dividing by six gives at least
$d|S|^3/6-\mu n^3/6\ge d\binom{|S|}{3}-\mu n^3/6$ edges in $S$,
which suffices for that direction. The infimum of forcing densities there
and the supremum of densities admitting arbitrarily large avoiding examples
describe the same threshold by monotonicity and negation of the quantifiers.

\subsection{The lower construction}\label{subsec:lower}

Write $r=k-1$, $q=1/r$ and $\rho_k=1-3q+3q^2$. Use the
Reiher--R\"odl--Schacht palette~\cite{RRS}, recalled in
\cite[\S2.1, p.~3]{LZ},
\[
 P_k=(\mathbb Z_r,A_k),\qquad
 A_k=\{(a,b,c):a\ne b,\ b\ne c,\ c\ne a+1\}.
\]
All color arithmetic is modulo $r$. Fixing $a$, the choice $b=a+1$ leaves
$r-1$ choices of $c$, and each of $r-2$ other possible $b$ leaves $r-2$.
Thus the link size is $(r-1)+(r-2)^2=r^2-3r+3$. Simultaneous translation
preserves $A_k$, so each fixed color in \emph{each} position occurs in
$|A_k|/r$ triples. Consequently every link has density $\rho_k$.

In a putative realization of the star, give each leaf its center-pair color,
increased by one for leaves before the center. Two of the $r+1$ labels
coincide. If both precede the center, the second and third colors of their
edge agree. If both follow it, the first and second agree. If they straddle
it, the third color is the first plus one. All three possibilities violate
$A_k$, proving badness.

Independently and uniformly color every unordered pair of $[n]$ in
$\mathbb Z_r$, and take precisely the increasing triples with allowed color
pattern. Every outcome is $S_k$-free. To prove uniformity even against
arbitrary $W$, set $M_{x,yz}=I(x,y,z)-\rho_k$ for distinct indices, and zero
otherwise. Put
\[
 B_{xx'}=\sum_{y,z}M_{x,yz}M_{x',yz}.
\]
For $x\ne x'$ a nonzero summand requires four distinct indices. Conditional on
the color of $yz$, the two indicators use disjoint remaining pair colors and
each has mean $\rho_k$ by the link count, whatever the order. Thus the product
of centered entries has mean zero. For fixed $x,x'$ the summands for disjoint
$\{y,z\}$ are independent, since they use disjoint sets of unordered pairs.
For each $(y,z)$ at most $4n$ ordered pairs intersect it, and every summand has
absolute value at most one. Hence $\mathbb E B_{xx'}^2\le4n^3$ off the
diagonal, while $|B_{xx}|\le n^2$. By Cauchy--Schwarz,
$\mathbb E\sum_{x,x'}|B_{xx'}|\le n^3+2n^{7/2}$. Choose an outcome at most
this large. Simultaneously for all $X,W$,
\[
 \left|\sum_{(y,z)\in W}\sum_{x\in X} M_{x,yz}\right|^2
 \le n^2\sum_{y,z}\left(\sum_{x\in X}M_{x,yz}\right)^2
 \le n^2\sum_{x,x'}|B_{xx'}|.
\]
The discrepancy is $O(n^{11/4})$, plus at most $3n^2$ for repeated indices.
This is $o(n^3)$, so $\rho_k\le\pidot(S_k)$.

\section{The common upper bound problem}

Let a bad palette have color set $\Omega$ and triple set $\mathcal P$.
Allow positive weights $w_i$ of sum one. Write $\rho$ for the probability
that three independent colors of law $w$ form a triple of $\mathcal P$
in the sampled order. Uniform weights recover the palette density.
For the three projections onto pairs of positions write $A=R_{12}$,
$B=R_{23}$ and $C=R_{13}$, using the same letters for their indicators.
Thus for independent colors $i,j,l$,
\begin{equation}\label{proj}
 \rho\le \E A(i,j)B(j,l)C(i,l).
\end{equation}
Following Lamaison and Wu~\cite[proof of Lemma~4]{LW} and Lin and
Zhou~\cite[Lemma~2.3]{LZ}, use the digraph on two copies of $\Omega$
with adjacency matrix
\[
 \begin{pmatrix}B&C\\ C^{\top}&A\end{pmatrix}.
\]
It is loopless and has no $T_{r+1}$, a list of $r+1$ distinct vertices
with all forward arcs. A loop would let all leaves use the same color
on the same side of the center. Given such a list, place its first-layer
vertices before the center and its second-layer vertices after it, keeping
the relative orders within layers. Cross arcs go both ways. Use the indicated
colors on pairs with the center and complete each leaf pair independently
by a witness in the relevant projection. Either construction contradicts
badness.

Let $A^+,A^-$ be the outgoing and incoming masses in $A$, and likewise
for $B$. Define functions on colors by
\[
 u=1-A^+,\quad v=1-A^-,\quad p=1-B^+,\quad z=1-B^-,
 \qquad x=\min(u,v),\quad y=\min(p,z).
\]
Both minima are positive by looplessness. The three link masses
$L_j(i)$ are the probabilities of an allowed triple conditional on
color $i$ in position $j$. In particular $L_2\le(1-v)(1-p)$.

\paragraph{Three leaves.}
We give the weighted version of Lamaison's argument
\cite[Theorem~6.1]{Lam}. For $D=A$ or $B^{\top}$, the two tails of
arcs with a common head cannot have an arc between them. Thus
\[
 \E (D^-)^2=\E_{i,j,l}D(i,l)D(j,l)
 \le \E_{i,j,l}(1-D(i,j))D(i,l)=\E (1-D^+)D^+\le1/4.
\]
Apply Cauchy--Schwarz to $\rho\le\E A^-B^+$ to get $\rho\le1/4$.

\section{A matching argument for \texorpdfstring{$k\ge5$}{at least five leaves}}\label{hallsection}

Fix $0<q=1/r\le1/4$. Suppose a bad palette has weighted density at least
$\pstar$. Maximize its cubic $\sum_{(i,j,l)\in\mathcal P}w_iw_jw_l$
over the closed simplex. Discard colors of weight zero and recompute all
projections on the resulting palette. It remains bad, and the maximizing
weights are interior on this face. The partial derivative in color $i$
is $L_1(i)+L_2(i)+L_3(i)$, counting repeated occurrences separately
\cite[\S4, Lemma~3]{KKLLSW}. Transferring weight between any two colors
shows that these derivatives are equal. Their weighted mean is $3\rho$,
so everywhere
\begin{equation}\label{link}
 L_1+L_2+L_3=3\rho\ge3\pstar .
\end{equation}

\subsection{A constraint from the links}

Fix the first color $i$ and put $U=\{j:A(i,j)=1\}$. Its mass is $1-u$.
Order $U$ first and its complement last, uniformly within each block.
Make a simple graph of the forward $B$ arcs in this order. It has no
$K_{r+1}$. Give vertices in $U$ weight $w_j$ and the rest weight $w_j/2$.
Counting edges in both directions, the expected weighted edge mass
includes the $B$ mass inside $U$ and from $U$ to its complement, each
once. Together these bound $L_1$ from above. Weighted Tur\'an
\cite{Turan} (by cloning for rational weights and then continuity) gives
$L_1\le(1-q)(1-u/2)^2$. Reversing the palette, which exchanges $A,B$
and transposes all projections, gives $L_3\le(1-q)(1-z/2)^2$.

Set $D(b)=3b/4-3b^2/16$. Since $(1-q)(b-b^2/4)\ge D(b)$ on $[0,1]$,
\eqref{link} gives
\begin{equation}\label{link2}
 D(u)+D(z)+v+p-vp\le7q-9q^2\le19/16.
\end{equation}
All decimals below are exact. Put $d=x+y$. The left side is at least
\[
 D(x)+D(y)+d-xy=7d/4-3d^2/16-5xy/8\ge7d/4-11d^2/32 .
\]
The last polynomial increases on $[0,2]$ and exceeds $19/16$ at $.81$.
Therefore
\begin{equation}\label{small}
 d<.81,\qquad xy<.165.
\end{equation}

\subsection{Matching the missing pairs}

We use a sampling form of the reciprocal degree bound
\cite[Claim~5 and Lemma~6]{LW}, \cite[Corollary~2.6]{LZ}.
In one internal layer, before drawing clocks, fix at each vertex the
lighter of its missing outgoing and missing incoming neighborhoods,
including itself, breaking ties deterministically. Then give each vertex
$i$ an independent exponential clock of rate $w_i$, and select it if its
clock rings first in its fixed neighborhood. Process selected vertices in order of
ringing. Prepend a vertex that chose outgoing and append one that chose
incoming. Each earlier selected vertex was outside the new vertex's
chosen neighborhood, so all forward arcs are present. The selection
probability is the rate divided by the chosen neighborhood mass.

Sample independently in $B$ and $A$. The respective inclusion
probabilities are $w_i/y_i$ and $w_j/x_j$. Pad each list to $r$ places
with dummy vertices. Match the two lists perfectly across missing
cross edges, declaring all edges incident to dummies missing.
Indeed, if Hall's condition~\cite{Hall} failed, a set on the left and
the complement of its neighborhood on the right would have total
size greater than $r$. They would be real vertices joined by all cross
edges. Their transitive orders concatenate to a forbidden $T_{r+1}$.

For fixed $i,l$ put $H(i,l)=\E_j A(i,j)B(j,l)\ge\max(0,1-u_i-z_l)$.
The probability that $i,l$ are matched is at most
$(1-C(i,l))w_iw_l/(y_i x_l)$. Give a left slot mass $b=y_i$ and a right
slot mass $a=x_l$, using mass zero and arbitrary finite degrees at dummies.
Subtracting the missing cross pairs in \eqref{proj} yields
\begin{align}
 \rho&\le\E(1-v)(1-p)-\E_{i,l}(1-C(i,l))H(i,l)\notag\\
 &\le\E(1-v)(1-p)-\E\sum_{\rm matched}ba(1-u_i-z_l).\label{match}
\end{align}
The last step first bounds the expected sum with $H(i,l)$ in place of
$1-u_i-z_l$, so negative terms cause no difficulty.

\subsection{Separating the endpoints}

Put $t=1/2-q$ and
\[
 f(b,h)=qb(1/2-h)+qt(b-q)
 -\frac{[b(1/2-h)-qt]^2}{4t}-t(b-q)^2 .
\]
The purpose of $f$ is to charge each slot independently of its partner.
Indeed,
\begin{align*}
 &ba(1-u_i-z_l)-f(b,u_i)-f(a,z_l)\\
 &\qquad=\frac{[b(1/2-u_i)-qt+2t(a-q)]^2+
                 [a(1/2-z_l)-qt+2t(b-q)]^2}{4t}\ge0 .
\end{align*}
Add $3q^2t$ at each slot. A dummy now contributes
$f(0,h)+3q^2t=3q^2t/4\ge0$, which we can discard. The shift costs
$3rq^2t=3qt$ on each side. By the inclusion probabilities,
\[
 \E\sum_{\rm matched}ba(1-u_i-z_l)\ge\E[F(y,u)+F(x,z)],
 \qquad F(b,h)=\frac{f(b,h)+3q^2t}{b}-3qt .
\]
The mean outgoing and incoming masses agree in each layer. Thus
$\E(u+z-v-p)=0$. With $\lambda=.42$ and $a_0=1-\lambda=.58$,
\eqref{match} gives
\begin{equation}\label{res}
 \pstar-\rho\ge\E\R,\quad
 \R=\pstar-(1-v)(1-p)+F(y,u)+F(x,z)+\lambda(u+z-v-p).
\end{equation}
Writing $V=(x-q)^2/x+(y-q)^2/y$, we obtain
\begin{align}
 \R&=R_0+\Delta+\frac{(u-x)P(u,x,y)+(z-y)P(z,y,x)}{4t},\label{expand}\\
 R_0&=\frac{3t^2-xy}{4t}V,\qquad
 \Delta=(a_0-x)(a_0-y)-(a_0-v)(a_0-p),\notag\\
 P(u,x,y)&=4t(\lambda-1.5q)+y(1-u-x).\notag
\end{align}
To verify it, write $b(1/2-h)-qt=t(b-q)-b(h-q)$. Expanding gives
\[
 F(b,h)=q(1/2-h)-2qt+\frac{2q^2t}b-\frac{5t(b-q)^2}{4b}
       +\frac{(b-q)(h-q)}2-\frac{b(h-q)^2}{4t}.
\]
At $u=v=x$ and $z=p=y$ the mixed term $(x-q)(y-q)$ cancels, leaving
$R_0$. Changing $u,z$ gives the two $P$ terms and changing $v,p$
gives $\Delta$.

\subsection{One pointwise estimate}

Using the full link constraints from \eqref{link}, including
$L_1\le1-u$, $L_3\le1-z$ and \eqref{link2}, we prove $\R\ge0$, with
equality only at $u=v=p=z=q$.
First $R_0\ge0$ by \eqref{small}, since $3t^2\ge3/16>xy$.
The bounds $L_1\le1-u$, $L_2\le(1-x)(1-y)$ and
$L_3\le1-q-D(y)$ in \eqref{link} give
\[
 u+x-1\le8q-9q^2-1-y(7/4-x-3y/16)
 \le .4375-.94y-.8125y^2.
\]
Here we used $x+y<.81$. The tangent at $.2$ to the final quadratic yields
\[
 y(u+x-1)\le y(.47-1.265y)\le\frac{.47^2}{4\cdot1.265}
 <.045\le4t(\lambda-1.5q).
\]
Thus both $P$ factors are strictly positive, by reversal.

If $x,y\le a_0$ and at least one of $v,p$ is at most $a_0$, then
$\Delta\ge0$ since $v\ge x$ and $p\ge y$. In this case equality forces
$x=y=q$ from $R_0$, then $u=x,z=y$ from the $P$ terms and $v=x,p=y$
from $\Delta$. Up to reversal two cases remain.

\paragraph{Both $v,p>a_0$.}
Write $E=\sqrt{(1-v)(1-p)}\le\lambda$. From \eqref{link2},
\[
 D(d)\le D(x)+D(y)\le3/16+E^2<D(.57),
\]
so $d<.57$. We have $a_0(d-.27)\le E^2$. This is immediate for
$d\le.27$. Otherwise $D(.27)>3/16$ and the secant slope from $.27$
to $d$ is $.75-.1875(.27+d)>.58$.
By AM--GM, $(v-a_0)(p-a_0)\le(\lambda-E)^2$. Consequently
\[
 \Delta\ge a_0^2-a_0d-(\lambda-E)^2
 \ge .0034+2E(\lambda-E)>0 .
\]

\paragraph{A large minimum $x>a_0$ with $p\le a_0$.}
Put $e=1-x$ and $h=x-a_0=.42-e$. By \eqref{small}, $y<.23$. Using $L_1\le e$,
$L_3\le1-q-D(y)$ and $3\pstar-(1-q)\ge9/16$ in \eqref{link} gives
\[
 e(1-p)\ge L_2\ge9/16-e+D(y).
\]
Thus $e>0$. We have $D(y)\ge1.68ey$ since
$.75-3(.23)/16>1.68(.42)$. The function $2-9/(16e)$ is concave with
value below $.67$ and derivative above $2.68$ at $e=.42$. Hence
\[
 p-y\le 2-9/(16e)-2.68y<2.68(.25-y-h).
\]
Expanding $\Delta$ gives
\[
 -\Delta=h(p-y)-(v-x)(a_0-p)\le2.68h(.25-y-h)\le.67(.25-y)^2.
\]
On the other hand, Cauchy--Schwarz gives $V\ge(x-y)^2/d$, and
\[
 3/16-xy\ge3/16-(.81-y)y\ge(.25-y)/2,\qquad
 (x-y)^2\ge(.33+.25-y)^2\ge1.32(.25-y).
\]
Since $(3t^2-xy)/(4t)$ increases in $t\ge1/4$, it follows that
$R_0\ge .66(.25-y)^2/d>.67(.25-y)^2$.

This proves the asserted pointwise estimate. By \eqref{res},
$\rho\le\pstar$, completing the upper bound for all $k\ge5$.

\section{Four leaves}\label{four}

For $q=1/3$ the coefficient $3t^2-xy$ in \eqref{expand} is negative
near $x=y=q$. In particular, setting all four missing degrees to
$q+\epsilon$ makes $\R<0$ for sufficiently small $\epsilon>0$.
We use the additional information in the joint pattern of
the three projections on a pair of colors. All weights in this section
may be arbitrary positive probability weights.

\begin{lemma}\label{triangle}
In a loopless $T_3$-free digraph define the symmetric kernel $S$ to be
$0$ on a nonedge or diagonal, $3/4$ on a pair with one arc and $1$ on
a pair with both arcs. For all nonnegative weights $m_i$,
\[
 \sum_{i,j}m_i m_j\big(1/2-S(i,j)\big)\ge0.
\]
\end{lemma}
\begin{proof}
Normalize nonzero weights to sum one. Maximize $\sum m_i m_jS(i,j)$
with smallest possible support. Two nonadjacent vertices in the support
would allow an affine weight transfer to an endpoint without loss.
Hence every pair there has an arc. Choosing one per pair gives a
tournament. Four vertices would contain a transitive triple, since
some vertex has two out-neighbors. On three vertices there must be a
directed cycle with no reverse arcs. The sum is then
$\tfrac34(1-\sum m_i^2)\le1/2$. On one or two vertices it is also at most
$1/2$.
\end{proof}

For an ordered pair of colors let
\[
 m(i,j)=A(i,j)+2A(j,i)+4B(i,j)+8B(j,i)+16C(i,j)+32C(j,i).
\]
For three independent colors $i,j,l$ put
$a=m(i,j), b=m(i,l), c=m(j,l)$, and abbreviate the bits of $c$ by
$(A_+,A_-,B_+,B_-,C_+,C_-)$ starting with the least significant.
Write $S_A(c)$ and $S_B(c)$ for the kernel values in the two layers.

Fix $i$ and give the two copies of $j$ weights $w_j L(a)$ and $w_j R(a)$
using the nonnegative arrays in Appendix~\ref{code}. Since $L(a)=0$
unless $B(i,j)=1$ and $R(a)=0$ unless $C(i,j)=1$, these weights are
supported on the $T_3$-free out-neighborhood of the first-layer copy of $i$.
Apply Lemma~\ref{triangle} there. With the cross term counted twice
by exchangeability of $j,l$, it gives $\E[Q(a,b,c)\mid i]\ge0$, where
\[
 \begin{split}
 Q(a,b,c)={}&(1/2-S_B(c))L(a)L(b)+(1/2-S_A(c))R(a)R(b)\\
             &+(1-2C_+)L(a)R(b).
 \end{split}
\]
For any real function $g$ on the $64$ types, $\E[g(a)g(b)\mid i]$
is the square of the conditional mean. Use the two functions $g,h$
in the appendix, and put $I=A(i,j)B(j,l)C(i,l)$. Define
\begin{equation}\label{score}
 W(a,b,c)=1600(3I-1)+4g(a)g(b)+6h(a)h(b)+12Q(a,b,c).
\end{equation}
It follows that $\E W\ge4800(\rho-1/3)$.

Let $\Sigma(a,b,c)$ sum $W$ over all six permutations of the three
positions and both choices of reversing the palette. Under reversal the
projections become $(B^{\top},A^{\top},C^{\top})$.
This preserves the hypotheses and the palette density. In particular
\begin{equation}\label{average}
 \E\Sigma\ge57600(\rho-1/3).
\end{equation}
The finite inequality verified in Appendix~\ref{code} is
\begin{equation}\label{fin}
 \Sigma(a,b,c)\le0\qquad(0\le a,b,c<64).
\end{equation}
This proves $\rho\le1/3$, finishing Theorem~\ref{main}.
No assumption that the sampled colors are distinct was made.

For later use put $M_0=48,M_1=47,M_2=31$, with indices in $\mathbb Z_3$.
The same check gives equality in \eqref{fin} precisely on
\begin{equation}\label{coherent}
 (a,b,c)=(M_s,M_t,M_{t-s})\qquad (s,t\in\mathbb Z_3).
\end{equation}
All other sums are at most $-216$. Thus for $\rho=1/3-\delta$ the probability
of a pattern outside \eqref{coherent} is at most $800\delta/3$.

The equality patterns explain the choice of tests. In the construction
$P_4$, $m(i,j)=M_{j-i}$. On $(M_0,M_1,M_2)$ the two functions $g,h$
take values $(20,-10,-10)$ and $(0,-10,10)$, so both conditional
means vanish. On these types $L,R$ take values $(0,10,20)$ and
$(0,0,10)$. The two parts of the complete bipartite out-neighborhood
each receive mass $20/3$, giving equality in Lemma~\ref{triangle}.

\section{Equality for palettes}\label{equality}

We take all weights positive, discarding zero-weight colors first.

\begin{theorem}\label{eqcase}
A weighted palette is $S_k$-bad of density $\pstar$ if and only if each
color $i$ can be labeled by an ordered pair $(\alpha_i,\beta_i)\in[r]^2$
with the following properties.
\begin{itemize}
\item Both label coordinates have uniform marginal distribution.
\item The support digraph with arcs $\alpha_i\to\beta_i$ is loopless
and $T_3$-free.
\item The palette allows exactly the triples $(i,j,l)$ satisfying
$\alpha_i\ne\alpha_j$, $\beta_j\ne\beta_l$ and $\beta_i\ne\alpha_l$.
\end{itemize}
\end{theorem}

\begin{proof}
For sufficiency, label the leaves before a proposed center by $\beta$ and
those after it by $\alpha$. All $r+1$ labels would have to be distinct.
Each of the three forbidden equalities has probability $q$, and any
two simultaneously have probability $q^2$ by conditioning on the shared
color. All three would give support arcs $a\to c,a\to b,c\to b$,
which would include a loop or form a $T_3$. Inclusion--exclusion gives
$\pstar$.

For necessity with $r\ge4$, an extremal positive weight vector already
maximizes the cubic, by Theorem~\ref{main} and its weighted proof.
Section~\ref{hallsection} therefore gives $u=v=p=z=q$ everywhere.
For $r=2$ the same conclusion follows from the three-leaf proof.
Indeed equality forces $D^+=1/2$ everywhere and $\E(D^-)^2=1/4$.
Since $\E D^-=1/2$, the variance is zero.

For either range, in each layer choose outgoing on every tie in the
clock experiment. The expected number selected is $1/q=r$, hence
every order selects exactly $r$ vertices, as all orders have positive
probability. A single arc between a pair is impossible. Exchanging
the first two vertices of the order would then change the number
selected by one, with all later decisions unchanged. Nonadjacency is
transitive. If $i,j$ and $j,l$ are nonadjacent pairs but $i,l$ are
adjacent, starting with $j,i,l$ selects one of the three while
$i,l,j$ selects two. Thus $A,B$ are complete bidirected multipartite
graphs, with each part of mass $q$. Give their parts labels $\alpha$
and $\beta$, respectively.

For $r\ge4$, the missing mass of $C$ is at least $q$ by the matching
argument. Indeed independent representatives from the two lists of
$r$ parts give at least $r$ missing pairs, and their expected number
is $r^2\E(1-C)$. Since $H\ge1-2q>0$ and
$\pstar=(1-q)^2-q(1-2q)$, the first line of \eqref{match} forces
$\E(1-C)=q$. Every choice of representatives therefore has exactly a
perfect matching of missing pairs. Changing one representative leaves
the other $r-1$ matched pairs fixed and hence the last one too.
Relabeling the parts gives $C(i,l)=\ind_{\beta_i\ne\alpha_l}$.

For $r=2$, equality in $\rho\le\E A^-B^+$ requires every triple
satisfying the first two inequalities to be allowed. The $2\times2$
joint distribution of $(\alpha,\beta)$ with uniform marginals either
has full support or is supported on a permutation. Full support gives
$C\equiv1$ by choosing a middle color with both labels prescribed,
contradicting the matching. In the permutation case the existence of
a middle color excludes exactly one $\alpha_l$ for each $\beta_i$,
bijectively, so the same relabeling is possible.

In both ranges \eqref{proj} must be tight, so all compatible triples
are present. Inclusion--exclusion now forces probability zero for
simultaneous failure of all three tests. A loop or a transitive triangle
on the label support would give positive probability, by the same three
arcs used in the sufficiency argument.

Finally let $r=3$. By \eqref{average}--\eqref{coherent}, every triple
of colors is coherent. Fix one color $o$ and let $m(o,i)=M_{s_i}$.
Then $m(i,j)=M_{s_j-s_i}$ for all $i,j$. Taking $\alpha_i=s_i$ and
$\beta_i=s_i+1$ modulo three gives the claimed relations. To see the
balance, let $b_0,b_1,b_2$ be the masses of the three classes.
The probability of a compatible triple is
\begin{equation}\label{balance}
 \sum_i b_i^2(1-b_i)+3b_0b_1b_2
 =\sum_{i<j}b_ib_j=1/3-\tfrac12\sum_i(b_i-1/3)^2.
\end{equation}
Indeed a compatible triple either has equal end labels or has three
distinct labels in one of three orders. Thus every mass is $1/3$
and every compatible triple is present.
\end{proof}

In particular, for four leaves equality gives only balanced blow-ups of
$P_4$, up to relabeling. With more leaves the two labels of a color
need not determine each other. For even $r\ge4$, partition $[r]$ into
equal halves and give equal weight to every ordered pair crossing the
partition, in both directions. The support is bipartite and both
marginals are uniform, so Theorem~\ref{eqcase} applies.

\paragraph{A quantitative consequence for four leaves.}
For density $1/3-\delta$, choose a root $o$ for which the conditional
probability of a pattern outside \eqref{coherent} is at most
$800\delta/3$, by averaging. Label as above, making arbitrary choices
when $m(o,i)$ is outside the three types, and let $\mathcal I$ be the
resulting (possibly unbalanced) blow-up of $P_4$ with class masses
$b_0,b_1,b_2$. The probability that $m(i,j)\ne M_{s_j-s_i}$ is at most
$800\delta/3$, since any such pair fails coherence through $o$. By a
union bound the ideal three tests differ from the actual projection
tests on a set of triple mass at most $800\delta$. Hence \eqref{balance}
gives $\sum_i(b_i-1/3)^2\le1602\delta$. At most $800\delta$ of the
actual triple mass lies outside $\mathcal I$. Since the mass of
$\mathcal I$ is at most $1/3$, the omitted ideal mass is at most
$1/3-(1/3-\delta-800\delta)=801\delta$, so the weighted symmetric
difference is at most $800\delta+801\delta=1601\delta$.

\clearpage
\appendix
\section{The finite inequality for four leaves}\label{code}

This Python~3 code checks \eqref{fin} and \eqref{coherent} over all
$64^3$ patterns. The functions \texttt{flip} and \texttt{rev} exchange
pair endpoints and reverse the palette, respectively. The function
\texttt{mass} returns $4S$. We found the arrays by numerical optimization
and integer adjustments. Verification uses only the listed integers.

{\fontsize{10}{10.55}\selectfont
\begin{verbatim}
from itertools import product

g = [ 10,  2, 15,  8,  6,-16,  4, -7,-10,-20,  2,-12,-18,-35, -1,-19,
      15, 14, 18, 12, -4, -6,  6, -3, -4, -8, 10, -4, -5,-21,  2,-10,
      18,  3, 14,  7,  4,-13,  7, -2,  2,-16, 11,-10, -8,-40, 14,-10,
      20, 12, 28, 21,  9,-11, 20,  3, 11,-15, 15,  0, -3,-17, 11, -4]
h = [ 14, -4, -2,-11, 15, -7, -6,-18, 16, 12,  5,  1, 23, -1,  2,  0,
      14, -3,  3,-18, 18,  9, 13,  6, 18, 11, 19,  7, 29,  9, 18, 10,
      -2,-24,-10,-20, -7,-16, -6,-17, -2, -8, -2, -2, -5,-13,  0,-10,
       0,-12, -6,-25,  9, -2,  3, -7, 15,  0,  8, -2,  7,  6,  9,  2]
L = [  0,  0,  0,  0, 18, 27, 15, 24,  0,  0,  0,  0, 20, 27, 15, 16,
       0,  0,  0,  0, 18, 22, 18, 30,  0,  0,  0,  0, 20, 19, 23, 20,
       0,  0,  0,  0, 14, 24, 16, 20,  0,  0,  0,  0,  6, 11,  5, 10,
       0,  0,  0,  0, 18, 23, 18, 23,  0,  0,  0,  0, 19, 24, 11, 18]
R = [  0,  0,  0,  0,  0,  0,  0,  0,  0,  0,  0,  0,  0,  0,  0,  0,
       7,  2,  4,  3, 10, 10, 10,  7,  7,  8,  6,  2,  9,  8, 12, 10,
       0,  0,  0,  0,  0,  0,  0,  0,  0,  0,  0,  0,  0,  0,  0,  0,
       0,  6,  3,  5,  2,  9,  8, 11,  3,  6,  5,  4, 10,  8,  6,  9]

for m in range(64):
    if min(L[m], R[m]) < 0 or (L[m] and not m&4) or (R[m] and not m&16):
        raise ValueError(m)
def flip(m):
    return 2*(m&21) + (m&42)//2
def rev(m):
    return flip(4*(m&3) + (m&12)//4 + (m&48))
def mass(m):
    return (0,3,3,4)[m&3]
def score(a,b,c):
    I = int(bool((a&1) and (c&4) and (b&16)))
    return (1600*(3*I-1) + 4*g[a]*g[b] + 6*h[a]*h[b]
            + 3*(2-mass(c>>2))*L[a]*L[b] + 3*(2-mass(c))*R[a]*R[b]
            + 12*(1-2*((c>>4)&1))*L[a]*R[b])
def total(a,b,c):
    x,y,z = flip(a),flip(b),flip(c)
    triples = [(a,b,c),(b,a,z),(x,c,b),(c,x,y),(y,z,a),(z,y,x)]
    return sum(score(i,j,k) + score(rev(i),rev(j),rev(k))
               for i,j,k in triples)

M = [48,47,31]
good = {(M[s],M[t],M[(t-s)%3]) for s,t in product(range(3), repeat=2)}
zeros, other = 0, -10**9
for p in product(range(64), repeat=3):
    v = total(*p)
    if p in good:
        if v != 0: raise ValueError(p,v)
        zeros += 1
    else:
        if v > -216: raise ValueError(p,v)
        other = max(other,v)
print(64**3, zeros, other)  # 262144 9 -216
\end{verbatim}
}

\paragraph{Formal verification.}
A complete Lean~4 (v4.37.1, Mathlib) formalization of the palette
upper bounds for all $k\ge3$, the pure-kernel verification of all
$64^3$ patterns in \eqref{fin}--\eqref{coherent} (without
\texttt{native\_decide}), the cyclic construction and finite
simultaneous discrepancy lower bound, Theorem~\ref{eqcase}, and the
quantitative stability bound for four leaves is available in the
companion repository
\href{https://github.com/Tchotchke/math-companions/tree/main/uniform-turan-stars}{github.com/Tchotchke/math-companions}
(directory \texttt{uniform-turan-stars}). All formalized results use
only Lean's standard axioms; Lamaison's palette upper bound for
hypergraphs is taken as an explicit hypothesis for the hypergraph
upper bound in Theorem~\ref{main}.

\end{document}